\documentclass[11pt]{article}
\usepackage[letterpaper,hmargin=0.87in,vmargin=0.78in]{geometry}
\usepackage{amsmath,amssymb,amsthm}
\usepackage[hidelinks]{hyperref}
\hypersetup{pdftitle={A narrow interval for the density of abundant powerful numbers},pdfauthor={Sarvesh Kapre}}
\newtheorem{theorem}{Theorem}

\DeclareMathOperator{\Prob}{Pr}
\newcommand{\EE}{\mathrm{E}}
\begin{document}
\begin{center}
{\LARGE\bfseries A narrow interval for the density of\\[2pt] abundant powerful numbers\par}
\vspace{7pt}
Sarvesh Kapre \quad December 13, 2026
\end{center}

\begin{abstract}
Among numbers in which every prime factor occurs at least twice, the
proportion whose proper divisors sum to more than the number itself
converges to a limit \(d\). We obtain
\(0.50727257<d<0.50728145\) by a calculation with integer bounds.
The computation can discard states far from the threshold after each
prime, because an exponential estimate controls all future contributions.
Two implementations with different rounding rules certify this interval.
The wider range in OEIS A363170 has also been addressed in earlier work.
\end{abstract}

\section{Statement}

A positive integer is powerful if every prime that divides it does so to
exponent at least two. It is abundant if its divisor sum \(\sigma(n)\)
exceeds \(2n\). Let \(P(X)\) count the powerful integers through \(X\),
including 1, and let \(A(X)\) count those that are abundant. Davenport
proved existence of the density of abundant numbers among all integers
\cite{davenport}. This note concerns the relative density within the
powerful integers, which themselves have zero natural density.

\begin{theorem}
The limit \(d=\lim_{X\to\infty} A(X)/P(X)\) exists and satisfies
\[
 \frac{584845462181831526}{2^{60}}
 \ \le d\ \le
 \frac{584855691980271291}{2^{60}}.
\]
In particular \(0.507<d<0.508\), as conjectured in OEIS A363170
\cite{eldar}. The same limit results when the denominator excludes 1.
\end{theorem}

JohannesDav's earlier submission \cite{jd} reports the interval
\([557458159572,558430413482]/2^{40}\) for this question. The interval
above lies strictly inside it and is about one hundredth as wide. This is
a comparison to the reported endpoints. Our proof does not require that
calculation. We make no claim to priority for the conjecture.

\section{The distribution of the abundancy ratio}

A powerful integer has a unique expression \(a^2b^3\) with \(a\ge1\)
and \(b\) squarefree \cite{golomb}. For an exponent \(e\) equal to zero or
at least two, the exponents in \(a,b\) are \((e-3(e\bmod 2))/2\)
and \(e\bmod 2\), respectively. It follows that
\[
P(X)=\sum_{b\ {\rm squarefree}}\left\lfloor\frac{\sqrt X}{b^{3/2}}\right\rfloor,
\qquad
\frac{P(X)}{\sqrt X}\longrightarrow
 C:=\sum_{b\ {\rm squarefree}}b^{-3/2}.
\]
The convergence follows by domination by \(b^{-3/2}\).

For a uniform powerful integer through \(X\), the law of \(b\) tends to
\(b^{-3/2}/C\) on the squarefree integers. The Euler product for \(C\)
shows that the divisibility indicators \(B_p\) of \(b\) in this law are
independent Bernoulli variables of parameter
\(\beta_p/(1+\beta_p)\), where \(\beta_p=p^{-3/2}\).
Given any fixed \(b\), \(a\) is uniform on an initial interval of
length tending to infinity. For any finite prime set, the joint
valuations of \(a\) tend to independent variables \(K_p\) with
\(\Prob(K_p=k)=(1-1/p)p^{-k}\). This follows by differencing counts
of multiples of products of prime powers. Domination by \(b^{-3/2}\)
allows averaging the finite-prime limits over \(b\). The conditional
limit is independent of \(b\), so the variables \(K_p\) are also
independent of all \(B_p\).

Define independent variables
\[
 E_p=2K_p+3B_p,\qquad
 Y_p=\log\big(1+p^{-1}+\cdots+p^{-E_p}\big),\qquad S=\sum_pY_p.
\]
Put \(q_p=\Prob(E_p>0)\). The union bound gives
\(1/p\le q_p\le1/p+\beta_p\), and
\(0\le Y_p\le \mathrm{1}_{E_p>0}/(p-1)\). Hence
\(\sum_p\EE Y_p<\infty\), and \(S\) is finite almost surely.

For the actual uniform powerful integer through \(X\), at each fixed
\(b\) there are at most \(\sqrt X/(p b^{3/2})\) choices with \(p\mid a\).
For \(p\mid b\) the total is at most
\(\sqrt X C\beta_p/(1+\beta_p)\), by the Euler product for \(C\).
Adding these bounds shows that the expected log contribution past \(H\) is at most
\[
 \frac{C\sqrt X}{P(X)}\sum_{p>H}\frac{p^{-1}+\beta_p}{p-1}.
\]
For every \(\delta>0\) this bounds the probability of a tail larger than
\(\delta\) after division by \(\delta\). The finite sums converge in law to
\(\sum_{p\le H}Y_p\), which tends to \(S\). To see the resulting weak
convergence, test against any bounded Lipschitz function. Replacing a full sum
by its truncation changes the expectation by at most the Lipschitz constant
times the corresponding expected tail. First send \(X\) to infinity and then
\(H\) to infinity. Thus \(\log(\sigma(n)/n)\) converges in law to \(S\).

We show that \(S\) has no atoms. For \(p\ge3\),
\(q_p=1-(1-1/p)/(1+\beta_p)\le1/2\). Write \(Y_p\) in distribution as
the product of an indicator of parameter \(2q_p\), a fair coin and an
independent strictly positive value with the conditional law of \(Y_p\)
given \(Y_p>0\). Make these choices independently at every prime.
Condition on the indicators and positive values at the first \(k\)
eligible primes and all contributions from outside that set. If exactly
\(r\) indicators are active, the subsets yielding any prescribed sum
form an antichain since each active contribution is positive. Sperner's
theorem \cite{sperner} bounds the conditional probability by
\(2^{-r}\binom r{\lfloor r/2\rfloor}\). The expected number of active
indicators diverges since \(\sum_p 1/p\) diverges, and their variance is
at most their mean. Consequently \(r\) tends to infinity in probability.
Averaging the conditional bound proves absence of atoms.
Thus \(d=\Prob(S>\log2)\). Excluding 1 from \(P(X)\) leaves the same limit.

\par\smallskip\noindent\emph{Classical route to existence.}
For fixed \(b\), subtract \(\log(\sigma(b^3)/b^3)\) from
\(\log(\sigma(a^2b^3)/(a^2b^3))\). The resulting function of \(a\)
is additive and has value \(\log(1+p^{-1}+p^{-2})\) at primes
\(p\nmid b\). This value is positive and \(O(1/p)\), so the
Erd\H os--Wintner and L\'evy criteria \cite{tv} give a continuous
limiting law. Mixing over \(b\) gives another existence proof. The
explicit prime model above will give the quantitative estimate.

\section{Keeping only the states near the threshold}

Let \(L=90\,000\,000\), \(Q=2^{60}\), and \(B=\lfloor L\log 2\rfloor
=62\,383\,246\). Use integer probability numerators at scale \(Q\).
We process primes through \(L\) in order. For each prime we use the
same lower probabilities in two separate runs. Round the displacement
\(L Y_p\) down in one run and up in the other. We first describe how
the states use these displacements, then certify the input data.

The initial state has mass \(Q\) at deficit \(w=B\). For a possible
displacement \(s\) with lower weight \(a/Q\), send \(\lfloor ma/Q\rfloor\)
units from a state of mass \(m\) at \(w\) to \(w-s\). Contributions from
different sources add. This procedure undercounts the true probability
of each class of paths, by induction and independence. Ignoring
unassigned mass is safe for either lower bound. In the downward run
a negative deficit proves abundance, since
\((B+1)/L>\log2\) and subsequent terms are nonnegative. Absorb those
states and sum their masses. In the upward run a state at \(w\ge0\)
has a true gap from \(\log2\) of at least \(w/L\). We will give a
lower bound for the probability of staying below the threshold.
Ignore negative deficits in this run.

\par\smallskip\noindent\emph{Early stopping.}
After prime \(p\), discard every state with \(w\ge\lceil 20L/p\rceil\).
In the downward run take no credit for these states. In the upward
run credit a fraction \(1-2^{-32}\) of their mass to the complement,
rounding down after aggregation. To prove the latter rule, for any
integer \(h\ge2\) write \(T_h=\sum_{\ell>h}Y_\ell\) over primes. Then
\[
 h\EE T_h\le h\sum_{n>h}\frac{1+n^{-1/2}}{n(n-1)}\le2,\qquad
 \EE 16^{hT_h}\le \exp(15h\EE T_h).
\]
The first inequality uses a telescoping sum. For the second, use
\(16^t\le1+15t\) for \(0\le t\le1\) on \(t=hY_\ell\), independence,
\(1+x\le e^x\) and monotone convergence. With \(h=p\), a discarded
state needs \(pT_p\ge20\) to cross. The probability is at most
\(e^{30}/16^{20}<3^{30}/2^{80}<2^{-32}\).
This applies conditionally on the past. Discarded prefixes at different
stages describe disjoint events because none is extended.

\par\smallskip\noindent\emph{The last bins.}
Each consecutive block of 30 integers beyond \(L\) contains at most
eight primes. In block \(j\ge0\) starting at \(L+30j+1\), bound
\(1/(n(n-1))\) by \(1/(L+30j)^2\). Summing the first term and
integrating the decreasing function for the rest gives
\[
 L\EE T_L\le8(1+L^{-1/2})\left(\frac1L+\frac1{30}\right)<\frac13.
\]
Thus for an upward state at \(w\ge1\) the probability of crossing
is at most
\[
 \min\left\{\frac{1}{3w},\,\frac{243}{16^{\min(w,20)}}\right\}.
\]
These bounds follow from Markov's inequality applied to \(LT_L\)
and to \(16^{LT_L}\), using \(e^5<243\). Round the minimum up at
scale \(Q\), subtract from one, multiply by the retained probability
and round down. Take no credit at zero. Subtracting total credited
mass from one gives the upper bound on \(d\).

\section{Independent arithmetic checks}

\par\smallskip\noindent\emph{Small primes.}
For each prime \(p\le10\,000\), retain pairs \((k,j)\) with
\(p^k<2^{55}\) and \(j\in\{0,1\}\).
The weight at \((k,j)\) is
\[
 \frac{(1-1/p)\beta_p^j}{p^k(1+\beta_p)}.
\]
Bound \(\beta_p\) above and below with integer square root at precision
\(2^{80}\), then round the resulting lower weight (using the smaller numerator and larger denominator) down to a multiple of
\(1/Q\). Omitted pairs contribute no mass to the lower weights.

For the log shift set \(u=1+p^{-1}+\cdots+p^{-2k-3j}\)
and \(v=(u-1)/(u+1)\in[0,1/3]\). Enclose \(\log u\) by
\[
 2\sum_{m=0}^{19}\frac{v^{2m+1}}{2m+1}
 \ \le\log u\ \le\
 2\sum_{m=0}^{19}\frac{v^{2m+1}}{2m+1} + v^{41}.
\]
The remainder estimate follows from \(2/(41(1-v^2))<1\).
Evaluate the inequalities with outward integer rounding at precision
\(2^{80}\), then round outward to the log grid. The same enclosure at
\(u=2\) places \(L\log 2\) strictly between \(B\) and \(B+1\).

\par\smallskip\noindent\emph{Larger primes.}
Only zero and positive exponents need to be distinguished. In the latter
case
\[
 1/p\le\log(1+p^{-1}+p^{-2})\le Y_p\le1/(p-1).
\]
For the first inequality differentiate \(\log(1+x+x^2)-x\) on
\([0,1]\). The lower and upper displacements are therefore
\(\lfloor L/p\rfloor\) and \(\lceil L/(p-1)\rceil\). Set \(A=2^{24}\)
and certify \(r^2\le pA^2<(r+1)^2\) by integer comparisons.
The probabilities of zero and positive exponent have lower bounds
\[
 \frac{(p-1)r}{pr+A},\qquad
 \frac{r+1+A}{p(r+1)+A},
\]
respectively, by replacing \(A\sqrt p\) with \(r\) or \(r+1\)
according to monotonicity. Round each down at scale \(Q\).
Since \(p<2^{27}\) and \(r+1<2^{38}\), the scaled numerators
fit in unsigned 128-bit arithmetic. Each state numerator is at most
\(Q\) and each convolution has total product sum at most \(Q^2\).

\newpage
\section{Reproducing the calculation}
The \href{https://github.com/sarveshkapre/discoveries/tree/467ff19a227145f620efb0b513e1ae558952ff79/solves/abundant-powerful-density}{proof package} contains the source, input digests and results. The forward calculation uses
\texttt{bands.py} and \texttt{bands.cpp}. After processing \(p\) at most
\(\lceil20L/p\rceil\) bins remain. An increasing scan of deficits
can update them in place because no transition increases the deficit.
The table gives the numerators at three horizons, all with denominator \(2^{60}\).
\begin{center}
\small
\begin{tabular}{r@{\quad}r@{\quad}r@{\quad}r}
\(L\) & Primes & Lower & Upper\\ \hline
900\,000 & 71\,274 & 584822426419154772 & 584986417211762019\\
9\,000\,000 & 602\,489 & 584842189112257310 & 584886243765346528\\
90\,000\,000 & 5\,216\,954 & 584845462181831526 & 584855691980271291
\end{tabular}
\end{center}

The second implementation, \texttt{incoming.py} and \texttt{incoming.cpp},
uses the series \(\sum_{i\ge1}z^i/i\) at \(z=1-1/u\le1/2\). It
bounds the remainder after 64 terms by \(z^{64}\) and uses directed
rounding at precision \(2^{112}\). It bounds the two Bernoulli
probabilities separately. For each destination, it sums incoming
products before dividing by \(Q\) and rounding down. The products
with negative destination are the residual of the exact total
product mass after subtracting all nonnegative destinations,
before rounding. Tail losses are rounded up directly in mass units.
This yields the nested interval
\([584845462299860956,584855690054225857]/2^{60}\) at the last horizon.
Both computations use the same probabilistic estimates.

\par\smallskip\noindent\emph{A finite check.}
Direct enumeration from \(a^2b^3\) gives
\(0,3,23,82,297,1000,3268,10534,33799\)
for \(A(10^j)\), \(1\le j\le9\). A divisor sieve agrees on the
individual numbers through \(10^5\). This comparison checks the
counting convention independently of the limiting calculation.

\par\smallskip\noindent\emph{Scope and authorship.}
The Lean files verify the square--cube parametrization, the count and
its asymptotic, the limiting weight of each squarefree factor and
a finite weighted antichain bound. The probability argument and the
numerical procedures are justified here and by executable checks.
Sarvesh Kapre directed the research. OpenAI Codex developed arguments,
wrote code and Lean proofs, ran checks and drafted this paper.

\end{document}